\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Joint recovery from modular fixed-point counts}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Joint Recovery from Modular Fixed-Point Counts on Finite Covers},
  pdfkeywords={finite group actions, cyclic subgroups, permutation characters, Burnside rings, congruences}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Cyc}{\mathcal C}
\newcommand{\DD}{\mathcal D}

\newcommand{\1}{\mathbf 1}

\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\Syl}{\operatorname{Syl}}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Joint Recovery from Modular Fixed-Point Counts\\ on Finite Covers}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $E\twoheadrightarrow G$ be a surjection of finite groups. We observe a lift of $g\in G$ through its numbers of fixed points in $k$ finite $E$-sets, reduced modulo $M$. A single decoder must recover a prescribed function of the conjugacy class of $\langle g\rangle$ on every lift. The individual counts may vary. For any $M$ and $k$ we give a finite test using only $G$ for the existence of such a cover and such actions. We characterize the individual residues that can descend from a cover by sharp congruences at every prime power. Requiring individual descent leaves the minimum number of channels unchanged if $M$ is a prime power or $G$ is nilpotent. For $M=15$ a binary state on a group of order $900$ needs exactly two channels on a double cover and cannot be recovered by any number of individually descending channels. For each $G$ one cover with nilpotent kernel attains every finite channel minimum.
\end{abstract}

\noindent\textbf{Keywords.} Finite group actions, permutation characters, modular fixed-point counts, cyclic subgroups, Burnside rings, group extensions.

\section{The recovery problem}\label{sec:problem}

How much can we learn about a group element from the numbers of points it fixes in several actions? We allow two sources of ambiguity. We see the counts only modulo $M$, and the element acting may be any lift to a larger group. We ask when the combined observations determine a prescribed value despite both ambiguities.

Let $\Cyc(G)$ be the set of $G$-conjugacy classes of cyclic subgroups of a finite group $G$, including the trivial subgroup. A \emph{state} is any function $f:\Cyc(G)\to\mathcal V$. Only its finite image matters. A \emph{cover} is a surjective homomorphism $\eta:E\twoheadrightarrow G$ of finite groups. Its degree is $|\ker\eta|$. For a finite $E$-set $X$ its mark at $T\le E$ is $m_X(T)=|X^T|$. On cyclic subgroups this is the permutation character evaluated at a generator.

Fix $M\ge2$ and $k\ge1$. We say that $k$ channels \emph{recover} $f$ modulo $M$ if some cover, some finite $E$-sets $X_1,\ldots,X_k$, and one function $\delta:(\Z/M\Z)^k\to\mathcal V$ satisfy
\begin{equation}\label{eq:decoder}
 \delta[(m_{X_i}(T)\bmod M)_{i=1}^k]
     = f([\eta(T)])\qquad\text{for every cyclic }T\le E.
\end{equation}
Equivalently, on input $g\in G$ the counts may be taken at any element of $\eta^{-1}(g)$. The same lift is used in every coordinate. All cyclic subgroups of $G$ occur as images, by lifting generators. We call the vector in~\eqref{eq:decoder} the \emph{record}. In taking minima we allow the empty record for a constant state and set the minimum to infinity if no finite family works.

A channel \emph{descends} to $G$ if its residue depends only on $[\eta(T)]$. In~\eqref{eq:decoder} only the decoded value must descend. For instance, reversing two axis labels simultaneously preserves whether the axes agree. In Section~\ref{sec:example} changing the lift can reverse both labels. The decoder detects agreement even though neither label has an intrinsic orientation on $G$.

\subsection{The source of the congruences}

For a cyclic subgroup $C$, write $C_p$ for its Sylow $p$-subgroup and $C_{p'}$ for its subgroup of order prime to $p$ and index a power of $p$. Thus $C=C_p\times C_{p'}$. We use $[C]_J$ for a conjugacy class in $J$, usually omitting the subscript. We write $\mathsf C_n$ for an abstract cyclic group of order $n$. The deletion at $p$ is $C\mapsto C_{p'}$. For a finite group $J$ and $C\le J$ cyclic with $C_p\ne1$, define
\begin{equation}\label{eq:weight}
 w_{J,p}(C)=1+\max\{s\ge0:\ \langle u^{p^s}\rangle=C_p,\
           u\in N_J(C_{p'}),\ u\text{ a }p\text{-element}\}.
\end{equation}
The maximum is over integers. We call $u$ a root of depth $s$ in this formula. Put $w_{J,p}(C)=\infty$ if $C_p=1$. A generator of $C_p$ witnesses $s=0$ in the nontrivial case.

\begin{lemma}[Orbit congruence]\label{lem:cycle}
For a finite $J$-set $X$ and $C_p\ne1$,
\[
               m_X(C)\equiv m_X(C_{p'})\pmod{p^{w_{J,p}(C)}}.
\]
\end{lemma}
\begin{proof}
Choose $u$ attaining the maximum in~\eqref{eq:weight}. It permutes $X^{C_{p'}}$. The points of that set fixed by $u^{p^s}$ are precisely $X^C$. The other cycles of $u$ have lengths divisible by $p^{s+1}$.
\end{proof}

The same conclusion follows by summing the prime-power congruences for traces of iterates~\cite[Corollary~4.5]{Dold} from exponent $s$ until a power acts trivially on $X^{C_{p'}}$. In a cyclic group of order four the involution has weight two at $2$. Modulo four its count agrees with the count at the identity. A generator has weight one and can already be distinguished from the identity modulo four by the action on two cosets. For a single descending channel we will show that the congruences above exhaust all constraints after passage to a suitable cover.

\paragraph{Why a normalizer occurs.}
Take $J=\mathsf C_3\rtimes\langle u\rangle$, where $u$ has order four and acts on $A=\mathsf C_3$ by inversion. For $C=A\langle u^2\rangle$ the weight at $2$ is two. The root $u$ permutes $X^A$ without centralizing $A$. Using only centralizing roots would give weight one, since $C_J(A)=C$. In particular $2\1_{[C]}$ modulo four would pass all the weakened congruences, although the counts at $C$ and $A$ must agree modulo four. Theorem~\ref{thm:desc} shows that the same restriction persists for descending marks on any cover.

\subsection{Background and contribution}

The table of marks and the arithmetic of the Burnside ring describe fixed-point data for a given group~\cite{Bouc,Jacobson}. For example, the primitive idempotents of the $p$-local complex representation ring are indexed by classes of cyclic $p'$-subgroups and come from the Burnside ring~\cite{Boehme}. They explain the partition by $[C_{p'}]$ that appears at the first digit. At higher precision we must determine which functions arise after varying the group over $G$. Even on $\mathsf C_p^2$ passing to a cover changes the possible residues. Lemma~\ref{lem:line} gives a function whose least cover degree grows with the precision.

Harman and Mundinger study higher congruences between character columns of a fixed group~\cite{HM}. Their Theorem~3.4 gives a congruence for unramified characters when a $p$-element commutes with the element being tested. For permutation actions Lemma~\ref{lem:cycle} can also use a root that merely normalizes the prime-to-$p$ part. Our converse allows the group of the action to vary. At the end of Section~\ref{sec:primary} we compare the two quantifiers for $p$-groups.

Finite-field implications provide another motivation. The descent argument in~\cite[Theorem~6.1]{Li} projects transitive actions to the base group in a problem about the existence of fixed points. Such projection can lose multiplicities. We retain these counts modulo $M$ and work with abstract finite covers, with no arithmetic realizability assumption.

We use the classical Gasch\"utz extension in its graph description~\cite{Graph}. Order growth on lifting is familiar from the theory of $p$-Frattini covers~\cite[Lifting Lemma~4.1]{FK}. Here we need control of the image of the entire normalizer of each cyclic $p$-subgroup with nontrivial image. Lemma~\ref{lem:relation} proves this by transfer. For the prime-power construction we use cyclotomic traces of products. The Ritter--Segal theorem on rational characters of $p$-groups~\cite{Ritter} provides context for the passage to permutation marks. We give a direct argument with subset orbits and cyclic quotients.

The main difficulty for prescribed $k$ is consistency. A separate test for each pair of states could choose incompatible records for the same lifted subgroup. The decoder needs one assignment for all pairs. Section~\ref{sec:test} gives that assignment problem entirely in $G$. Its necessity uses compatible choices on every cover. Its sufficiency combines a relation cover with the exact prime-power construction. The squarefree case bypasses that construction.

\section{A finite test in the original group}\label{sec:test}

The extra data attached to a cyclic subgroup will be cosets. When the $p$-part of a cyclic subgroup is deleted, we need to remember how the remaining parts were lifted. We attach one point to each primary part. Its stabilizer controls which roots must still impose a congruence after these choices.

\subsection{The finite domain}

For each prime $r\mid |G|$, form a labelled disjoint union
\begin{equation}\label{eq:omega}
 \Omega_r=\coprod_{(A,V)}G/V,\qquad
 1\ne A\le V\le N_G(A),
\end{equation}
where $A$ runs over the actual cyclic $r$-subgroups and $V$ has cyclic Sylow $r$-subgroups. For $x=tV$ in the summand $(A,V)$ put
\[
 A(x)=tAt^{-1},\qquad G_x=tVt^{-1}.
\]
These definitions are independent of the representative $t$. The stabilizer under left translation is exactly $G_x$. Replacing the coset by the pair $(A(x),G_x)$ could enlarge its stabilizer.

Consider the tuples
\begin{equation}\label{eq:tuples}
 d=(C,(x_r)_{r\mid |C|}),\quad C\le G\ \text{cyclic},\quad
 x_r\in\Omega_r,\quad A(x_r)=C_r,\quad C\le G_{x_r}.
\end{equation}
They exist for every $C$, since $(C_r,C)$ is admissible. Take orbits under conjugation on $C$ and simultaneous left translation on the cosets. Denote the orbit set by $\DD(G)$ and use $d$ also for an orbit. Write $c(d)=[C]$. Deletion $\partial_p d$ replaces $C$ by $C_{p'}$ and drops $x_p$ if present, keeping the other points. We use the full domain unless the restriction to maximal $V$ is specified.

For $C_p\ne1$ set
\begin{equation}\label{eq:tupleweight}
\begin{split}
 L(d,p)&=N_G(C_{p'})\cap\bigcap_{r\mid |C|}G_{x_r},\\
 w_p(d)&=1+\max\{s\ge0:\ \langle u^{p^s}\rangle=C_p,\
                   u\in L(d,p)\text{ a }p\text{-element}\}.
\end{split}
\end{equation}
The subgroup $L(d,p)$ is defined on representatives. Its conjugacy class and the weight are well defined on orbits. The maximum includes $s=0$ since $C\le L(d,p)$. Put $w_p(d)=\infty$ when $C_p=1$. For $C=1$ the list of cosets is empty.

\begin{theorem}[Fixed number of channels]\label{thm:main}
Let $G$ be finite and $M\ge2$, $k\ge1$. A state $f$ satisfies~\eqref{eq:decoder} on some finite cover if and only if one can assign $z_d\in(\Z/M\Z)^k$ to all $d\in\DD(G)$ so that
\begin{align}
 z_d&\equiv z_{\partial_p d}
       \pmod{p^{\min(a,w_p(d))}} && (p^a\parallel M),\label{eq:condition}\\
 z_d=z_e&\ \Longrightarrow\ f(c(d))=f(c(e)) && (d,e\in\DD(G)).\label{eq:separate}
\end{align}
Here $p^a\parallel M$ means $a=v_p(M)>0$ and congruences are coordinatewise. The criterion remains equivalent if for each $A$ only inclusion-maximal admissible $V$ are retained in~\eqref{eq:omega}. In either form any feasible instance can be realized on a cover with nilpotent kernel contained in the Frattini subgroup of the covering group.
\end{theorem}

In particular, variables with the same $c(d)$ may receive different vectors. Forcing them to agree would remove the freedom illustrated in Section~\ref{sec:example}.

\paragraph{Proof strategy.}
We construct maps of finite sets
\begin{equation}\label{eq:maps}
             \Cyc(H)\xrightarrow{\ \sigma\ }\DD(G)\xrightarrow{\ \tau\ }\Cyc(E).
\end{equation}
Here $E$ is any proposed cover and $H$ is one particular cover depending only on $G$. Each map preserves the projected class, commutes with deletion and weakly increases the weights. Pulling marks back along the right arrow proves necessity in Section~\ref{sec:comparison}. The left arrow in Section~\ref{sec:relation} pulls a proposed assignment back to $H$. For both arrows, a congruence at the target implies the required, possibly weaker, congruence at the source. Sections~\ref{sec:primary} and~\ref{sec:global} prove the realization theorem needed to finish sufficiency. Neither arrow requires a homomorphism between $H$ and $E$.

\subsection{Testing feasibility and minimizing the number of channels}

For each $p^a\parallel M$ let $\mathcal B_p$ be the partition of $\DD(G)$ obtained by joining $d$ to $\partial_p d$ whenever $w_p(d)\ge a$ and taking connected components. If $p\nmid |G|$ this is the discrete partition.

\begin{corollary}\label{cor:free}
Recovery with some finite number of channels is possible precisely when $f\circ c$ is constant on the common refinement of the $\mathcal B_p$. If so, at most
\[
       \max_{p^a\parallel M}\lceil\log_p|\mathcal B_p|\rceil
           \ \le\ \lceil\log_2|\DD(G)|\rceil
\]
channels suffice, allowing zero channels for a constant state.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:condition} forces the residue modulo $p^a$ to be constant on every block of $\mathcal B_p$. Conversely, label the blocks injectively by vectors of base-$p$ digits of the stated length. Multiply the vectors by $p^{a-1}$. All lower precision congruences then hold automatically. Combine the vectors by the Chinese remainder theorem. Equality of the combined labels means membership in the same block for every prime, giving~\eqref{eq:separate}.
\end{proof}

\paragraph{Why keep the smaller congruences?}
Take $G=\mathsf C_2^2$, $M=4$, and give its four cyclic subgroups different states. Each nontrivial $A$ admits only $V=A$, so there is one orbit over each class. All three nontrivial weights are one. The partition $\mathcal B_2$ is discrete, yet the four residues of a single channel must have the same parity. At most two distinct values remain. Two channels work by assigning the four vectors in $\{0,2\}^2$.

\begin{corollary}[Size of the test]\label{cor:size}
Let $n=|G|$ and $b=\lfloor\log_2 n\rfloor$. Then $|\DD(G)|\le n^{(b+1)^2}$. Given the multiplication table of $G$ and an explicit state table, one can construct the constraints and verify a proposed assignment in time quasipolynomial in $n$ and polynomial in the bit lengths of $M,k$ and the state table, after truncating $k$ as below. Unrestricted-channel feasibility can be decided within the same bound.
\end{corollary}
\begin{proof}
Every subgroup has at most $b$ generators by successive doubling. Lists of length $b$ padded with identities therefore yield all subgroups. There are at most $n$ cyclic subgroups, so each $\Omega_r$ has at most $n^{b+2}$ points. At most $b$ primes occur in a tuple, giving $n^{1+b(b+2)}$ as an upper bound even before taking orbits.

Enumerate the lists, close under multiplication and check the subgroup conditions directly. A cyclic Sylow $r$-subgroup exists exactly when some element has order the full $r$-part of the group order. Orbits and weights can be computed by enumerating group elements. Only primes dividing $n$ can impose nontrivial congruences. Remove their powers from $M$ by division. If a residual factor remains, the common refinement in Corollary~\ref{cor:free} is discrete. There is no need to factor that residual integer.

For a nonconstant state replace $k$ by $\min(k,\lceil\log_2|\DD(G)|\rceil)$ using Corollary~\ref{cor:free} and padding by zero channels. The certificate consists of that many residues per orbit. Checking the congruences and all pairs gives the bound. A constant state is immediate.
\end{proof}

For a nonconstant state with a successful partition test, searching the bounded range of $k$ gives the exact minimum. The size estimate does not provide a deterministic quasipolynomial search algorithm for a prescribed smaller $k$.

\section{Two channels can succeed where descent fails}\label{sec:example}

We give a sharp example before proving Theorem~\ref{thm:main}. Its construction requires only the first digit of a mark.

\begin{lemma}[First digit]\label{lem:first}
On a finite group $J$, the marks of finite $J$-sets modulo $p$ are precisely the functions $[C]\mapsto h([C_{p'}])$. For squarefree $M$ these functions can be chosen independently at the primes dividing $M$.
\end{lemma}
\begin{proof}
Necessity follows from Lemma~\ref{lem:cycle}. For every cyclic $p'$-class choose a representative $A$, a Sylow $p$-subgroup $P$ of $N_J(A)$, and the set $J/AP$. A cyclic $p'$-subgroup fixing a coset is conjugate into $A$ since $AP/A$ is a $p$-group. The diagonal count at $A$ is $[N_J(A):AP]$, prime to $p$. Ordering the classes by size gives a triangular matrix invertible modulo $p$. Take multiplicities in $\{0,\ldots,p-1\}$. To combine primes, multiply the respective multiplicities by nonnegative integers that are one modulo that prime and zero modulo the other primes, and take the disjoint union.
\end{proof}

\begin{theorem}\label{thm:fifteen}
There is a group of order $900$ with a binary state whose minimum modulo $15$ is two channels. Every recovery uses at least sixteen distinct records. Both minima are attained on a cover of degree two, which is also minimal. No family of channels individually descending to the group can recover the state modulo $15$.
\end{theorem}
\begin{proof}
Let $B=\F_3^2\times\F_5^2$ and
\[
 G=B\rtimes\langle u,v\rangle,\qquad
 \langle u,v\rangle\simeq\mathsf C_2^2.
\]
Here $u$ acts trivially and $v$ swaps the two coordinates in both vector spaces. Let $L_{p,i}$ be the $i$th coordinate line in $\F_p^2$. Every square lies in $B$, whose exponent is $15$, so the exponent of $G$ divides $30$. Set $f([C])=1$ if $|C|<30$ or if $C$ is conjugate to
$\langle u\rangle L_{3,1}L_{5,1}$. Set $f=0$ otherwise.

\emph{Failure of individual descent.}
For each $p\in\{3,5\}$, the residue of a descending channel modulo $p$ depends only on $[C_{p'}]$. Indeed, lift $C$ to a cyclic subgroup and apply deletion there, using that deletion commutes with taking images. The two subgroups
\[
          \langle u\rangle L_{3,1}L_{5,1},\qquad
          \langle u\rangle L_{3,1}L_{5,2}
\]
have conjugate deletions at each of $3$ and $5$ but different states. This also excludes the identity cover.

\emph{Lower bound without descent.}
Restrict any proposed cover to the inverse image of $B\times\langle u\rangle$ and choose a subgroup minimal among those still mapping onto it. The kernel lies in the Frattini subgroup, the intersection of the maximal subgroups, since otherwise a proper subgroup would still surject. All maximal subgroups are therefore normal, being inverse images from the abelian quotient. Hence the chosen subgroup is nilpotent. Indeed, a proper Sylow normalizer would lie in a normal maximal subgroup, contradicting the Frattini argument inside that maximal subgroup.

Choose a cyclic lift of $\langle u\rangle$ in the Sylow $2$-factor. In each of the Sylow $3$- and $5$-factors choose cyclic lifts of the trivial subgroup, the two axes and one other line, denoted by $0,1,2,*$. These choices can be made independently and their products are cyclic. For the trivial image choose the trivial subgroup. The resulting state table is
\[
\begin{array}{c|cccc}
  3\text{-part}\ \backslash\ 5\text{-part} &0&1&2&*\\ \hline
 0&1&1&1&1\\
 1&1&1&0&0\\
 2&1&0&1&0\\
 *&1&0&0&0
\end{array}
\]
By Lemma~\ref{lem:cycle}, the vector modulo three depends only on the column and that modulo five only on the row. If two rows had the same vector modulo five, their entries would agree in every column by the Chinese remainder theorem. The rows are distinct, so their four vectors differ. The same argument applies to the four columns modulo three. Since every row occurs with every column there are at least sixteen combined records. One channel gives at most fifteen.

\emph{An explicit double cover.}
Take $E=B\rtimes D_8$, where $D_8=\langle R,S\mid R^4=S^2=1,\ SRS=R^{-1}\rangle$ acts through $R\mapsto v$, $S\mapsto u$. The resulting map $\eta:E\to G$ has kernel $\langle R^2\rangle$. For a cyclic $T\le E$ put $X=T_2$, $Y=\eta(T_3)$, $Z=\eta(T_5)$. If $\eta(X)=\langle u\rangle$, then $X$ is either $\langle S\rangle$ or $\langle R^2S\rangle$. Indeed these two reflections act trivially on $B$, so a nonzero component in $B$ would introduce an odd factor in the order. Read axis labels in their original order in the first case and in reverse order in the second. Conjugation by $R$ switches the two reflections and simultaneously swaps both pairs of axes. Conjugation by $B$ or $S$ preserves the labels in this case.

Define a symbol $b(X,Z)$ as follows, and use the same rule for $b(X,Y)$.
\[
 b(X,Z)=\begin{cases}
 0&\eta(X)=1\text{ or }Z=1,\\
 i&\eta(X)=\langle u\rangle\text{ and } Z\text{ has axis label }i,\ i=1,2,\\
 *&\text{otherwise}.
 \end{cases}
\]
These symbols are conjugacy invariant. The first depends only on $[T_{3'}]$, the second only on $[T_{5'}]$. Index $0,1,2,*$ by $0,1,2,3$, respectively. If the two indices are $i,j$, take the two-channel vector
\[
       (i\bmod3,\lfloor i/3\rfloor)\pmod3,\qquad
       (j,0)\pmod5 .
\]
Lemma~\ref{lem:first} realizes both pairs of digits by two sets modulo $15$. Decode to one if either symbol is $0$ or if the two symbols have the same label in $\{1,2\}$. The former condition detects a missing primary part in the image. The latter detects precisely the aligned pairs of axes over $\langle u\rangle$. This verifies~\eqref{eq:decoder} for every lift, with exactly sixteen possible records by the lower bound and the four choices for each symbol.
\end{proof}

\paragraph{What changes between lifts?}
Over $\langle u\rangle L_{3,1}L_{5,1}$, the choices $X=\langle S\rangle$ and $X=\langle R^2S\rangle$ give symbol indices $(1,1)$ and $(2,2)$, hence records $(1,0)$ and $(2,0)$ modulo $15$. The second channel in this encoding descends to $G$. It tests only whether the first symbol is $*$, which is unchanged by reversing the labels. To make both channels vary, replace the second set by the disjoint union of the two. The invertible map $(a,b)\mapsto(a,a+b)$ preserves recoverability and the number of records.

\paragraph{A numerical check.}
For the original encoding, the two sets obtained by solving the triangular systems of Lemma~\ref{lem:first} can be taken to have $6{,}150$ and $7{,}500$ points. The accompanying computation lists the orbit multiplicities and checks both counts on all $320$ cyclic subgroups of $E$. It uses exactly sixteen records. No optimality of the set sizes is asserted.

\section{Compatible choices on an arbitrary cover}\label{sec:comparison}

We first prove necessity. The normal complement theorem and Schur--Zassenhaus allow a lift of a cyclic primary subgroup to be chosen before any of the other primary parts are specified. We recall the group-theoretic details, using standard finite group theory as in~\cite{KS}.

\begin{lemma}[Lifting a cyclic primary normal subgroup]\label{lem:lift}
Let $E\twoheadrightarrow L$ be any finite cover with $p$-group kernel. Suppose $L$ has cyclic Sylow $p$-subgroups and a nontrivial normal cyclic $p$-subgroup $A$. There is a subgroup $J\le E$ surjecting onto $L$ such that its Sylow $p$-subgroups are cyclic. If $K=\ker(J\to L)$, the full inverse image $\widetilde A$ of $A$ in $J$ is then cyclic and normal. Every prime-to-$p$ subgroup of $J$ whose image centralizes $A$ centralizes $\widetilde A$.
\end{lemma}
\begin{proof}
Choose $J$ minimal among the subgroups of $E$ mapping onto $L$. Its kernel $K$ is contained in $\Phi(J)$ because a maximal subgroup not containing $K$ would be a proper supplement to $K$, hence would still map onto $L$. In particular $K$ has no proper supplement in $J$.

We show that $L$ has a normal prime-to-$p$ subgroup $L_0$ such that $L/L_0$ has a normal cyclic Sylow $p$-subgroup. Set $C=C_L(A)$ and take $P\in\operatorname{Syl}_p(L)$. The normal subgroup $A$ lies in $P$, so $P\le C$ as $P$ is cyclic. The action of $N_C(P)$ on $P$ factors through $N_C(P)/P$, a $p'$-group, and fixes $A$ pointwise. An automorphism of a cyclic $p$-group of prime-to-$p$ order fixing a nontrivial subgroup is the identity, as follows by reducing its multiplier modulo $p$. Thus $N_C(P)=C_C(P)$. Burnside's normal complement theorem gives a normal $p$-complement $L_0$ of $P$ in $C$. This complement is characteristic in $C$, since it consists of all the $p'$-elements of $C$. Hence $L_0$ is normal in $L$ and $C/L_0\simeq P$ is the normal Sylow $p$-subgroup of $L/L_0$.

The inverse image of $L_0$ in $J$ has normal Hall subgroup $K$. By Schur--Zassenhaus it has a complement $L_0'$ to $K$, isomorphic to $L_0$. All such complements are conjugate by $K$. This inverse image is normal in $J$, so the conjugacy assertion gives $J=K N_J(L_0')$. As $K\le\Phi(J)$, the normalizer is $J$, and $L_0'\trianglelefteq J$.

Pass to $\bar J=J/L_0'$. It maps onto $L/L_0$ with primary kernel in its Frattini subgroup (images of Frattini subgroups under epimorphisms lie in the Frattini subgroup). The preimage $P'$ of $C/L_0$ is the normal Sylow $p$-subgroup of $\bar J$. By Schur--Zassenhaus, $\bar J=P'V'$ where $V'$ is a complement to $P'$ of order prime to $p$.

The epimorphism $P'\to C/L_0$ induces a surjective $V'$-equivariant map from $P'/\Phi(P')$ onto the one-dimensional Frattini quotient of $C/L_0$. If its kernel were nonzero, Maschke's theorem would give a proper invariant subspace mapping isomorphically onto that quotient. Its inverse image $P''<P'$ is $V'$-invariant and surjects onto $C/L_0$ (surjectivity modulo the Frattini subgroup suffices). Hence the proper subgroup $P''V'<\bar J$ surjects onto $L/L_0$, contrary to the Frattini-kernel property. The dimension of $P'/\Phi(P')$ is therefore one, so $P'$ is cyclic. Sylow $p$-subgroups of $J$ map isomorphically to $P'$ because $L_0'$ is a $p'$-group. This proves the first conclusion.

The inverse image $\widetilde A$ is a normal $p$-group and is contained in a cyclic Sylow subgroup. The last assertion follows from the same automorphism fact used above. A prime-to-$p$ action on $\widetilde A$ trivial on its nontrivial quotient $A$ is trivial.
\end{proof}

\begin{proposition}[Simultaneous lifting]\label{prop:compare}
For each finite cover $\eta:E\twoheadrightarrow G$ there is a map $\tau:\DD(G)\to\Cyc(E)$. Writing $\tau(d)=[T]$, one has
\begin{equation}\label{eq:compare}
 [\eta(T)]=c(d),\qquad \tau(\partial_p d)=[T_{p'}],\qquad
 w_{E,p}(T)\ge w_p(d)
\end{equation}
simultaneously at every prime. This holds also with the maximality convention in Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Choose a minimal subgroup $E'\le E$ mapping onto $G$, with kernel $N$. Then $N\le\Phi(E')$. For a Sylow subgroup $U$ of $N$, the Frattini argument gives $E'=N N_{E'}(U)$. Hence $N_{E'}(U)$ supplements $N$, so minimality gives $N_{E'}(U)=E'$. Thus $N$ is nilpotent. Restricting any proposed family of actions to $E'$ preserves recovery, because every lift in $E'$ was already a lift in $E$. This observation applies to any number of families simultaneously.

If $N=1$, use the inverse isomorphism to lift $C$ itself. Otherwise put
\[
 E_r=E'/N_{r'},\qquad \eta_r:E_r\twoheadrightarrow G,\qquad
 E'\simeq\prod_{G,\,r\mid |N|}E_r ,
\]
where $N_{r'}$ is the product of the Sylow factors away from $r$. The fiber product consists of tuples with equal image in $G$. The natural map into it is injective and the orders agree. Each factor has $r$-group kernel.

\paragraph{Choices in one factor.}
Fix $r$. A complement over an $r'$-subgroup means a complement to the kernel inside its inverse image. Such complements exist and are conjugate by the kernel by Schur--Zassenhaus. For an actual tuple~\eqref{eq:tuples} with $r\nmid |C|$, choose any complement $T_r(d)$ over $C$ in $E_r$. This includes every tuple if $r\nmid |G|$.

For each summand $(A,V)$ of $\Omega_r$ choose once and for all a subgroup $J\le\eta_r^{-1}(V)$ as in Lemma~\ref{lem:lift}. Write $K=\ker(\eta_r|_J)$ and $\widetilde A=(\eta_r|_J)^{-1}(A)$. For each point $x=tV$ fix a representative $t$ and a lift $b_x$ of $t$ in $E_r$. When $r\mid |C|$ use $x=x_r$. Then $B=t^{-1}C_{r'}t$ lies in $V$ and centralizes $A$. Choose a complement $W$ over $B$ in $J$ and put
\[
                    T_r(d)=b_x(\widetilde A W)b_x^{-1}.
\]
By Lemma~\ref{lem:lift}, $W$ centralizes $\widetilde A$. In both cases $T_r(d)$ is cyclic and maps onto $C$, with precisely the primes of $C$ in its order. The map is an isomorphism on parts away from $r$.

\paragraph{Conjugation and deletion.}
Suppose $g\in G$ takes one tuple to another. When $r\nmid|C|$, adjust any lift of $g$ by the kernel to match the two complements. Otherwise $x'=gx$ belongs to the same summand as $x$, and $(t')^{-1}gt\in V$. Lift this last element to $y\in J$. It normalizes $\widetilde A$ and conjugates $W$ to a complement over the new $B$. Adjust $y$ by $K$ to match the chosen complement. The conjugator $b_{x'}yb_x^{-1}$ projects to $g$.

For any $p$, the groups $T_r(\partial_p d)$ and $T_r(d)_{p'}$ are conjugate by an element over $1$. If $p=r$ or $r\nmid|C|$, both are complements over $C_{p'}$. Otherwise deletion keeps $x_r$, so the two choices use the same $J,b_x,\widetilde A$. The new complement and $W_{p'}$ are conjugate by $K$.

\paragraph{Lifting a root without changing the selected subgroup.}
Let $C_p\ne1$ and let $u$ witness $s$ in~\eqref{eq:tupleweight}. It normalizes $C_{p'}$ and centralizes $C_p$, hence normalizes every primary part of $C$. If $r\nmid|C|$, choose a complement over the $r'$-group $\langle C,u\rangle$, adjusting it to contain $T_r(d)$. This is possible since the subgroup over $C$ inside the complement is itself a complement over $C$. The lift of $u$ then normalizes $T_r(d)_{p'}$ and its $p^s$th power generates $T_r(d)_p$ by the isomorphism with $\langle C,u\rangle$.

Otherwise $u$ fixes $x_r$, so $v=t^{-1}ut\in V$ normalizes $B$. If $p=r$, any lift $y\in J$ of $v$ is an $r$-element, since the preimage of $\langle v\rangle$ is an $r$-group. This preimage is cyclic, and $y$ generates it because its image generates a nontrivial quotient. As $\langle v^{r^s}\rangle=A$, the inverse image of $A$ has index $r^s$ in this cyclic group, so $\langle y^{r^s}\rangle=\widetilde A$. Adjust $y$ by $K$ to normalize $W$ using complement conjugacy. The power assertion holds for every lift and survives the adjustment.

If $p\ne r$, choose a complement over the $r'$-group $\langle B,v\rangle$ in $J$, adjusted to contain $W$. The lift $y$ of $v$ in this complement is a $p$-element with $\langle y^{p^s}\rangle=W_p$. It normalizes $W_{p'}$ and also $\widetilde A$ by normality in $J$. In both cases $b_xyb_x^{-1}$ is a witness over the specified element $u$.

\paragraph{Assembly.}
Take $T(d)$ to be the fiber product of the $T_r(d)$ over $C$. It is abelian. For each prime $p$ all factors except possibly the $p$-factor map isomorphically on $p$-parts. Hence $T(d)_p$ identifies with $T_p(d)_p$ if that factor occurs and with $C_p$ otherwise. Thus $T(d)$ is cyclic and introduces no new primes. Deletion is componentwise.

Conjugators in all factors project to the same $g$ for a change of tuple and to $1$ for deletion. They therefore assemble in $E'$. All witnesses project to the same $u$, giving a $p$-element in $E'$ whose $p^s$th power generates $T(d)_p$ by the primary description. It normalizes $T(d)_{p'}$ componentwise. If $C_p=1$ then $T(d)_p=1$. Taking the $E$-class of $T(d)$ proves~\eqref{eq:compare}.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{thm:main}]
Take as $z_d$ the given record at $\tau(d)$. Lemma~\ref{lem:cycle} and~\eqref{eq:compare} give~\eqref{eq:condition}. The decoder gives~\eqref{eq:separate} since these are actual records on the cover. The same choices work for every coordinate.
\end{proof}

\section{A cover with controlled normalizer images}\label{sec:relation}

We now construct the left arrow of~\eqref{eq:maps}. We need a cover $\pi:H\twoheadrightarrow G$ satisfying the following condition at every prime $r$.
\begin{equation}\label{eq:control}
 \begin{gathered}
 L\le H\text{ cyclic of }r\text{-power order},\quad \pi(L)\ne1\\
 \Longrightarrow\quad \pi(N_H(L))\text{ has cyclic Sylow }r\text{-subgroups}.
 \end{gathered}
\end{equation}

\begin{lemma}[Normalizer images in a relation cover]\label{lem:relation}
Choose a presentation $F/R=G$ with $F$ free of finite rank $l$. For each prime $p$ the cover
\[
     \eta_p:Q_p=F/([R,R]R^p)\longrightarrow G
\]
satisfies~\eqref{eq:control} at $r=p$. Here $R^p$ denotes the subgroup generated by the $p$th powers in $R$. The kernel is elementary abelian of rank $1+(l-1)|G|$.
\end{lemma}
\begin{proof}
Use the Cayley graph $\Gamma$ of the chosen presentation with vertices $G$ and an oriented edge from $g$ to $ga_i$ for each generator image $a_i$. Index edges by $(g,i)$. Keep all loops and distinguish opposite generator edges even when $a_i$ is an involution. A reverse traversal contributes the negative of an edge. This is the graph model of the Gasch\"utz extension~\cite{Graph}.

For $D\le G$ let $F_D$ be its preimage in $F$. Reading edge labels identifies the fundamental group of $D\backslash\Gamma$ based at $D$ with $F_D$. The space of cycles over $\F_p$ is therefore $F_D/[F_D,F_D]F_D^p$. For $D=1$ its dimension gives the kernel rank by counting edges and vertices. Conjugation on the kernel corresponds to left translation of cycles, since the initial and returning paths of a conjugated loop cancel as chains.

For $D\le B\le G$ transfer of chains from $B\backslash\Gamma$ to $D\backslash\Gamma$ sums all lifts of each edge or vertex. It commutes with boundary, is injective in both dimensions by disjointness of the lift sets, and composes along towers. In particular $B$-invariant cycles on $\Gamma$ are transfers of cycles downstairs. Invariance gives a chain downstairs, and injectivity on vertices gives zero boundary.

Take $L=\langle x\rangle\le Q_p$ as in~\eqref{eq:control}, let $g=\eta_p(x)$, $A=\langle g\rangle$ and $m=|A|>1$. A word for $x$ gives a cycle $v$ in $A\backslash\Gamma$ mapping to $gA^p\ne1$ under the induced map to $A/A^p$. Its transfer to $\Gamma$ is the chain of $x^m$, since the path permutes all $m$ sheets in one cycle. Hence $w=x^m$ is nonzero in the kernel and has order $p$.

Let $T$ be a Sylow $p$-subgroup of $\eta_p(N_{Q_p}(L))$. It contains $A$ since $A$ is a normal $p$-subgroup of the image. Its preimage in the normalizer is a $p$-group, so it centralizes the unique order-$p$ subgroup of $L$. Indeed the automorphism group of that subgroup has order $p-1$. Thus $w$ is $T$-invariant and transfers from $T\backslash\Gamma$. By composition and injectivity, $v$ transfers from there as well.

To compute the image of this transfer in $A/A^p$, take a loop based at $T$ in $T\backslash\Gamma$ projecting to $t\in T$. The circuits above it in $A\backslash\Gamma$ have sheet length $j=\operatorname{ord}_{T/A}(tA)$, since $A\trianglelefteq T$. Join each initial sheet $Ab$ to the base sheet by a path and return along its reverse. The added chains cancel. With the joining path directed from $A$ to $Ab$ the resulting based loop contributes $bt^jb^{-1}$, where $b\in T$. These elements have the same image in $A/A^p$ since the $p$-group $T$ acts trivially there. Thus the image is
\[
                         (t^jA^p)^{[T:A]/j}.
\]
This is the usual coset formula for transfer. Based loops span the cycle space, and $v$ has nontrivial image. Some such value must be nontrivial, forcing $j=[T:A]$ and $t^j$ to generate $A$. Thus $T=\langle t\rangle$.
\end{proof}

Take $H$ to be the fiber product of the $Q_r$ over $G$ for the primes $r\mid |G|$ with noncyclic Sylow $r$-subgroups. If there are none, take $H=G$. The kernel is abelian. For primes omitted from the product the condition is automatic in $G$. For the remaining primes, a cyclic $r$-subgroup with nontrivial projection remains such in the $r$-factor, and its normalizer projects into the corresponding normalizer. Thus~\eqref{eq:control} holds. In particular the construction includes the trivial group.

\begin{proposition}\label{prop:push}
For any cover satisfying~\eqref{eq:control} there is a map $\sigma:\Cyc(H)\to\DD(G)$ preserving the projected class, commuting with deletion and weakly increasing every weight. It works also with only maximal admissible $V$.
\end{proposition}
\begin{proof}
For each $H$-class of cyclic $r$-subgroups with nontrivial image choose $L_0$ in the class and set $A=\pi(L_0)$. By~\eqref{eq:control} we may choose a maximal admissible $V$ containing $\pi(N_H(L_0))$. Attach to $L=hL_0h^{-1}$ the point $x(L)=\pi(h)V$ of the summand $(A,V)$. Two transporters differ on the right by an element of $N_H(L_0)$, so this is well defined and equivariant.

For cyclic $D\le H$ put $C=\pi(D)$ and take $x_r=x(D_r)$ for $r\mid|C|$. Since $D$ normalizes $D_r$ the tuple satisfies~\eqref{eq:tuples}. Its orbit is $\sigma([D])$. Deletion leaves the other points unchanged. A witness for~\eqref{eq:weight} normalizes all primary parts of $D$, so its image fixes all the retained points and normalizes $C_{p'}$. If $C_p\ne1$, applying $\pi$ to the equality $\langle u^{p^s}\rangle=D_p$ shows that the image witnesses the same exponent in~\eqref{eq:tupleweight}. Otherwise the new weight is infinite.
\end{proof}

\begin{proof}[Sufficiency for squarefree $M$]
Pull the proposed assignment back along $\sigma$. In each coordinate its residue at $p\mid M$ depends only on the class after deletion at $p$. Lemma~\ref{lem:first} realizes these residues simultaneously on $H$. By~\eqref{eq:separate} equal records give equal states, which defines the decoder on all used records. Extend it arbitrarily elsewhere.
\end{proof}

\section{Sharp indicators on finite \texorpdfstring{$p$}{p}-groups}\label{sec:primary}

Throughout this section $p$ is fixed. For a finite group $J$, call a function on $\Cyc(J)$ \emph{realizable at precision $a$} if its values modulo $p^a$ are the descending marks of a finite set on some cover of $J$ with $p$-group kernel. We also evaluate such functions at elements, meaning at their generated subgroups.

For a finite $p$-group $P$ and $1\ne D\le P$ cyclic write
\[
 d_P(D)=\max\{s:\ \langle x^{p^s}\rangle=D,\ x\in P\}
       =\max_{D\le L\le P,\ L\ {\rm cyclic}}\log_p[L:D].
\]
Thus $w_{P,p}(D)=1+d_P(D)$.

\begin{theorem}[Sharp primary indicators]\label{thm:primary}
For every $a\ge1$, every finite $p$-group $P$ and every nontrivial cyclic $D\le P$, the function
\begin{equation}\label{eq:goal}
                p^{d_P(D)+1}\1_{[D]}
\end{equation}
is realizable at precision $a$. When $a>d_P(D)+1$ no coefficient of $p$-adic valuation less than $d_P(D)+1$ is possible in place of $p^{d_P(D)+1}$ even allowing arbitrary finite kernels.
\end{theorem}

For the lower bound lift a generator of a largest cyclic overgroup of $D$ to a $p$-element, using a Sylow subgroup of its preimage. The fixed count at its $p^{d_P(D)}$th power agrees with the size of the set modulo $p^{d_P(D)+1}$ by the cycle argument. The images of the two tested subgroups are $D$ and $1$.

For sufficiency we first build a sum of labels on fixed coordinates that detects $[D]$. We then express a function of this sum as a sum over subsets. For large subsets a divisibility estimate permits induction. For small subsets we need a different argument to avoid losing a factor of $p$.

\subsection{Operations on realizable functions}

Taking fiber products of covers over the same base permits any finite list of realizations to be used together. The new kernel is a product of $p$-groups. Disjoint union and Cartesian product add and multiply marks. Signed combinations are allowed because every negative multiplicity can be replaced by a nonnegative one modulo $p^a$. There is also pullback along any homomorphism $J'\to J$, by taking the fiber product with the cover of $J$.

\begin{lemma}[Induction from a subgroup]\label{lem:ind}
If $U\le J$ and $b$ is realizable on $U$ at precision $a$, then so is
\begin{equation}\label{eq:ind}
       (\ind_U^J b)(g)=\sum_{y\in (J/U)^g} b(t_y^{-1}gt_y)
\end{equation}
on $J$, where $t_y$ represents the left coset $y$. In particular, if $D\le U$ is cyclic, induction sends $\1_{[D]_U}$ to $[N_J(D):N_U(D)]\1_{[D]_J}$ as an identity of functions.
\end{lemma}
\begin{proof}
Let $\rho:B\twoheadrightarrow U$ be a realizing cover. Choose $t_U=1$. We use the left permutation action $(g b')_y=b'_{g^{-1}y}$ on coordinates. In $B^{J/U}\rtimes J$ use the subgroup of pairs $(b',g)$ satisfying
\[
                  \rho(b'_y)=t_y^{-1}g t_{g^{-1}y}.
\]
The right side is a cocycle by cancellation of representatives. Projection onto $J$ is surjective by independent lifts and has kernel $(\ker\rho)^{J/U}$. Over $U$ the coordinate $U$ is fixed, so evaluating there gives a homomorphism to $B$ over $U$. Pull the realizing set back along it and induce from the preimage of $U$. Over a fixed coset $y$ a lift of $g$, conjugated by a lift of $t_y$ into the preimage of $U$, acts with the mark prescribed at $t_y^{-1}gt_y$ because the original mark descends to $U$. Counting over fixed cosets proves~\eqref{eq:ind} on every lift. For a generator of $D$ the cosets contributing to the indicated class function are precisely $N_J(D)U/U$, proving the last assertion.
\end{proof}

\subsection{A sum on fixed coordinates}

Put $d=d_P(D)$, $m=p^{d+1}$ and $R_m=\Z/m\Z$. Let $Q\twoheadrightarrow P$ be the cover in Lemma~\ref{lem:relation} at $p$, with projection denoted by a bar. Write
\[
          \Omega=\coprod_{[C]\in\Cyc(Q)} Q/C,\qquad
          v_L=\1_{\Omega^L}\in R_m^\Omega
\]
for each actual cyclic subgroup $L$ of $Q$. We use one representative in each summand. The $v_L$ form a basis of a direct summand $V$ of $R_m^\Omega$. Indeed, choosing one point with stabilizer exactly $L$ for every $L$ produces the unitriangular minor $(\1_{C\le L})_{L,C}$ in an inclusion order. The chosen rows are distinct since a point has only one stabilizer. The splitting is only needed over $R_m$, so any functional on $V$ extends to the ambient module. As $qv_L=v_{qLq^{-1}}$ and the dot product is invariant, it gives an equivariant surjection $R_m^\Omega\to V^*$.

For each representative $C$ projecting to the class of $D$, the image $B_C=\overline{N_Q(C)}$ is cyclic by Lemma~\ref{lem:relation}, since $P$ is a $p$-group. If $[B_C:\bar C]=p^s$ then $s\le d$. Choose a generator of $B_C$, send it to $p^{d-s}\in R_m$ and compose with projection to obtain a homomorphism $\lambda_C:N_Q(C)\to R_m$. This works since $|B_C|\ge p^{s+1}$. A generator of $\bar C$ is a unit power of the $p^s$th power of our generator, so its image has order $p$. For the other representatives put $\lambda_C=0$.

Choose $t_L\in Q$ with $L=t_LCt_L^{-1}$ for the representative $C$ of $[L]$. Define
\[
 \gamma(q)(v_L)=\lambda_C(t_L^{-1}q\,t_{q^{-1}Lq}),\qquad
 J=\{(u,q)\in R_m^\Omega\rtimes Q:\ \langle u,-\rangle|_V=\gamma(q)\}.
\]
The argument of $\lambda_C$ normalizes $C$. Inserting the intermediate transporter gives $\gamma(qq')=\gamma(q)+q\gamma(q')$ under the dual action. The cocycle identity makes $J$ a subgroup, and surjectivity of the pairing gives a lift of every $q$. Thus $J$ is a $p$-group surjecting onto $Q$. For $h=(u,q)\in J$ evaluation at $v_{\langle q\rangle}$ gives
\begin{equation}\label{eq:sum}
 S(h)=\sum_{x\in\Omega^q}u_x,\qquad
 \begin{cases}
  S(h)\text{ has order }p,&[\langle\bar q\rangle]=[D],\\
  S(h)=0,&\text{otherwise}.
 \end{cases}
\end{equation}

Indeed, for $L=\langle q\rangle$ the two transporters in $\gamma(q)(v_L)$ coincide. The element $t_L^{-1}qt_L$ generates the representative $C$, so the assertion follows from the definition of $\lambda_C$. The sum $S$ need not be a homomorphism. Realizing a function of $S$ as a mark is the remaining step.

\subsection{A finite-difference estimate}

Let $q_0=p^d$ and
\[
 \mathcal R_d=\Z[z]/(1+z^{q_0}+\cdots+z^{(p-1)q_0}).
\]
Here $z^m=1$. Define a linear functional $T_d:\mathcal R_d\to\Z$ by
\[
          T_d(z^b)=m\1_{m\mid b}-q_0\1_{q_0\mid b}.
\]
Every monomial multiple of the defining polynomial maps to zero, so the formula is well defined. It is the sum over the primitive $m$th roots, obtained by subtracting the sum over all $q_0$th roots from the sum over all $m$th roots. In particular it is invariant under $z\mapsto z^i$ for $p\nmid i$.

The function
\begin{equation}\label{eq:trace}
 F_d(s)=T_d(1-z^s)=m-q_0-m\1_{s=0}+q_0\1_{q_0\mid s},
                     \qquad s\in R_m,
\end{equation}
is an integral linear combination of permutation marks on the additive group $R_m$. Use the constant mark, the regular action and the regular action on the quotient of order $q_0$. By~\eqref{eq:sum}, $F_d(S(h))$ is precisely~\eqref{eq:goal} pulled back to $J$.

\begin{lemma}\label{lem:trace}
Let $u_1,\ldots,u_j$ be nonzero residues in $R_m$, $j\ge1$, with least $p$-adic valuation $r$. Set $v=\lfloor\log_p j\rfloor$ and
\[
                 \tau=T_d\left(\prod_{i=1}^j(1-z^{u_i})\right).
\]
Then $v_p(\tau)\ge r+1+v$. If $r=d$ and $j\ge2p-1$, then $v_p(\tau)\ge d+2+v$. We take $v_p(0)=\infty$.
\end{lemma}
\begin{proof}
Divide all labels by $p^r$. The formula on monomials expresses $\tau$ as $p^r$ times the corresponding value of $T_h$ with $h=d-r$. Put $Q_0=p^h$, $e=Q_0(p-1)$ and $\lambda=1-z$ in $\mathcal R_h$. The new product belongs to $\lambda^j\mathcal R_h$. Reduction modulo $p$ makes the defining polynomial $(z-1)^e$, so $\lambda^e\in p\mathcal R_h$. Also
\[
 T_h(\mathcal R_h)\subseteq Q_0\Z,\qquad
 T_h(\lambda^{Q_0}\mathcal R_h)\subseteq pQ_0\Z.
\]
For the latter, use $\lambda^{Q_0}\equiv1-z^{Q_0}\pmod p$. In $T_h(z^b)-T_h(z^{b+Q_0})$ the terms with coefficient $Q_0$ cancel.

For $j<Q_0$ we get valuation at least $d$, sufficient since $v<h$. For $j\ge Q_0$ factor off $\lambda^{Q_0}$ and then as many blocks of $e$ powers as possible. This gives
\[
 v_p(\tau)\ge d+1+\left\lfloor\frac{j-Q_0}{Q_0(p-1)}\right\rfloor
 \ge d+1+\frac{p^{v-h}-1}{p-1}\ge r+1+v .
\]
For $r=d$ the floor becomes $\lfloor(j-1)/(p-1)\rfloor$. If $j\ge2p-1$ and $v=1$ it is at least two. For $v\ge2$ it is at least $1+p+\cdots+p^{v-1}\ge v+1$.
\end{proof}

\paragraph{Relation to Fleck--Weisman congruences.}
The intermediate bound also follows from the classical congruence in~\cite[Theorem~1.0, $\ell=0$]{SunWan}. To see this, put
\[
 B_e(j,b)=\sum_{0\le i\le j,\ p^e\mid i+b}(-1)^i\binom ji .
\]
After division of the labels by $p^r$, expand the product as an integral combination of $z^b(1-z)^j$. Its trace on each such term is $p^{h+1}B_{h+1}(j,b)-p^h B_h(j,b)$. For $j\ge p^h$, the congruence bounds the valuation of $B_{h+1}$ below by $\lfloor(j-p^h)/\varphi(p^{h+1})\rfloor$. The bound for $B_h$ is at least one larger if $h>0$, and $B_0=0$. In Section~\ref{sec:induction} this divisibility compensates for the normalizer index introduced by induction.

\subsection{The two-dimensional starting case}

\begin{lemma}[A line at all precisions]\label{lem:line}
For a line $D\le\F_p^2$ and $a\ge2$, the function $p\1_{[D]}$ modulo $p^a$ is realized by a transitive set of size $p^a$ on a cover of degree $p^{a-1}$. Both sizes are minimal for this prescribed function, even with arbitrary kernels.
\end{lemma}
\begin{proof}
In $\mathcal R_0$ write $\lambda=1-z$ and let $B=\mathcal R_0/\lambda^a\mathcal R_0$. Multiplication by $\lambda$ on the free integral module $\mathcal R_0$ has determinant $\Phi_p(1)=p$, where $\Phi_p$ is the cyclotomic polynomial. Thus $|B|=p^a$ and $B/\lambda B\simeq\F_p$. Use the affine action of $B\rtimes\mathsf C_p$ on $B$ by $x\mapsto z^i x+u$. Map $(u,i)$ to $(u\bmod\lambda,i)$, identifying the second axis with $D$. This is a surjective homomorphism since $z\equiv1\bmod\lambda$, with kernel of order $p^{a-1}$. Translations give transitivity. For the familiar cyclotomic construction of groups of maximal class, compare~\cite[Section~3]{DE}.

For $i=0$ the count is zero modulo $p^a$. For $i\ne0$ the elements $1-z^i$ and $1-z$ generate the same ideal by geometric sums in both directions. Multiplication by $1-z^i$ thus has image of index $p$ and kernel of size $p$. Hence the fixed-point equation has $p$ solutions if $u\in\lambda B$ and none otherwise. This realizes the function, also for $p=2$.

A realizing set must be nonempty with size divisible by $p^a$ by the identity mark. For a cover $E\twoheadrightarrow\F_p^2$ with kernel $N$, sum the fixed counts over all elements of $E$. By orbit counting this sum is divisible by $|N|p^2$, while modulo $p^a$ it is $|N|p(p-1)$. If $v_p(|N|)<a-1$, the latter has valuation strictly below both $a$ and $v_p(|N|)+2$, a contradiction. Thus $p^{a-1}\mid |N|$.
\end{proof}

\subsection{Induction on precision and depth}\label{sec:induction}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:primary}]
We induct on $a+d$ simultaneously for all finite $p$-groups. For $a\le d+1$ the empty set works. Take $a>d+1$ and form $J$ as in~\eqref{eq:sum}. We work over $J$ until the last step.

For $h=(u,q)$, expansion of $1-\prod_{x\in\Omega^q}z^{u_x}$ gives
\begin{equation}\label{eq:expand}
 F_d(S(h))=\sum_{\varnothing\ne U\subseteq\Omega^q}
     (-1)^{|U|+1}T_d\left(\prod_{x\in U}(1-z^{u_x})\right).
\end{equation}
Choose one $U$ per $J$-orbit of nonempty subsets of $\Omega$. Let $K$ and $K_0$ be its setwise and pointwise stabilizers. Define $b_U$ on $K$ by the trace factor in~\eqref{eq:expand} for $h\in K_0$, and by zero elsewhere. This is a function of the class of the cyclic subgroup. Indeed, conjugation is given by
\[
 (v,t)(u,q)(v,t)^{-1}=(v+tu-tqt^{-1}v,tqt^{-1}).
\]
At $tx$ for $qx=x$, the two contributions from $v$ cancel and the transported label is $u_x$. Replacing a generator by a power prime to $p$ multiplies all these labels by the same unit and preserves the trace. The identity causes no ambiguity. By~\eqref{eq:ind}, the contribution of the orbit in~\eqref{eq:expand} is $(-1)^{|U|+1}\ind_K^J b_U$. A fixed coset gives a setwise invariant subset, and its summand vanishes unless this subset is pointwise fixed.

It suffices to realize $b_U$ over $K$. The group $K$ can be larger than the initial group $P$, which is why the induction parameter does not include the group order.

\paragraph{Large subsets, $j=|U|\ge2p-1$.}
Treat separately each $K$-class of cyclic subgroups $L=\langle h\rangle$ with $b_U(h)\ne0$. Here $h\in K_0$, $L\ne1$, and all $u_x$ for $x\in U$ are nonzero. Choose a coordinate $x$ of least valuation $r$. Write $K_x$ for its stabilizer in $K$ and put
\[
 p^t=[N_K(L):N_{K_x}(L)]\le[K:K_x]\le j .
\]
We have $L\le K_x$. Evaluation at $x$ is a homomorphism $K_x\to R_m$, and if $\langle y^{p^s}\rangle=L$ in $K_x$ then $h$ is a power of $y^{p^s}$. Consequently $u_x\in p^sR_m$. Thus $d_{K_x}(L)\le r$.

If $r<d$, Lemma~\ref{lem:trace} makes $b_U(h)/p^t$ an integer divisible by $p^{r+1}$. Induction at precision $a$ and smaller depth realizes
\[
             \frac{b_U(h)}{p^t}\1_{[L]_{K_x}} .
\]
Inducing to $K$ restores the factor $p^t$ by Lemma~\ref{lem:ind}. If $r=d$, the stronger estimate makes $b_U(h)/p^{t+1}$ an integer divisible by $p^{d+1}$. Apply induction at precision $a-1$ and depth at most $d$ to this coefficient times the same indicator. Induce to $K$ and take $p$ copies. The coefficient becomes $p\cdot p^t\cdot(b_U(h)/p^{t+1})=b_U(h)$, while the error becomes divisible by $p^a$. All divisions have been made on integer coefficients before realizing them. Summation over the classes gives $b_U$.

\paragraph{Small subsets, $1\le j\le2p-2$.}
The permutation group $K/K_0$ has order one or $p$, since $v_p(j!)\le1$. On $K_0$ inclusion--exclusion gives
\begin{equation}\label{eq:small}
 b_U(h)=\sum_{\varnothing\ne W\subseteq U}(-1)^{|W|+1}
              F_d\left(\sum_{x\in W}u_x\right).
\end{equation}
Each label sum is a homomorphism on $K_0$. We must extend the sum by zero to $K$. For an orbit of $p$ subsets $W$, induce one term from $K_0$ to $K$. This gives the entire orbit sum on $K_0$ by transport of labels, and vanishes elsewhere since $K_0$ is normal.

For an invariant $W$ the sum defines a homomorphism $\ell:K\to R_m$. If $K=K_0$, use~\eqref{eq:trace} directly. Otherwise write $\epsilon:K\to\mathsf C_p$ for the quotient map. When $d>0$, consider on $R_m\times\mathsf C_p$ the function
\[
                   (s,i)\longmapsto \1_{i\ne0}F_d(s).
\]
It is constant on generators of each cyclic subgroup, divisible by $p$, and supported on subgroups of depth zero since an element with $i\ne0$ cannot be a $p$th power. By induction at depth zero, applied to each cyclic class in the support, it is realizable at precision $a$. Subtract its pullback by $(\ell,\epsilon)$ from $F_d(\ell)$ to obtain the required extension. When $d=0$, $F_0(s)=p\1_{s\ne0}$. The extension is exactly the pullback of Lemma~\ref{lem:line} by $(\epsilon,\ell)$ for the second axis.

The two ranges cover every nonempty subset, including for $p=2$. Using Lemma~\ref{lem:ind} and a common fiber product now realizes~\eqref{eq:expand} on a cover of $J$ with $p$-group kernel. Composing with $J\twoheadrightarrow P$ still gives a $p$-group kernel. Equation~\eqref{eq:sum} gives the required descent to $P$.
\end{proof}

\subsection{Comparison with fixed-group character congruences}

For a finite $p$-group $Q$ put
\[
 b_Q(x)=\min_\chi v_p(\chi(x)-\chi(1)),
\]
where $\chi$ runs over rational-valued ordinary characters. These are integer-valued and are the characters unramified at $p$ in this case~\cite[Remark~2.4]{HM}. Question~5.4 of that paper concerns $b_Q(x)$ for a fixed group. Theorem~\ref{thm:primary} gives the following variant with varying covers. For a finite $p$-group $P$, $1\ne g\in P$ and $d=d_P(\langle g\rangle)$,
\begin{equation}\label{eq:character}
 \min_{\substack{\eta:Q\twoheadrightarrow P\\ Q\text{ a finite }p\text{-group}}}
       \ \max_{\eta(x)=g} b_Q(x)=d+1 .
\end{equation}
Indeed choose $y$ with $y^{p^d}=g$, taking a suitable generator of a largest cyclic overgroup. Lift $y$ to any such $Q$ and take its $p^d$th power. At that lift of $g$, the character congruence of~\cite[Theorem~3.4]{HM} applied at the identity gives the lower bound for every $\chi$. For the upper bound, Theorem~\ref{thm:primary} at precision $d+2$ gives one permutation character whose difference from its degree is $p^{d+1}$ modulo $p^{d+2}$ on \emph{every} lift of $g$. A fiber product of the witnessing covers works simultaneously for all $g\ne1$, with the character allowed to depend on $g$.

\paragraph{An extra congruence on the base group.}
For an odd prime $p$, take the upper unitriangular group $P$ of degree three over $\F_p$, with center $Z$ of order $p$. Compare~\cite[Example~3.6]{HM}. Writing elements as $I+N$, the relation $N^3=0$ gives exponent $p$. Elementary transvections in positions $(1,2)$ and $(2,3)$ generate all central transvections by commutators, so $[P,P]=Z$. A transitive action $P/U$ has equal marks at $1$ and $Z$ if $Z\le U$. Otherwise $Z$ fixes no point and $[P:U]\ge p^2$, since every subgroup of index $p$ contains $[P,P]$. Equality is attained by a noncentral subgroup of order $p$. Thus the difference for permutation marks on $P$ is always divisible by $p^2$. On a cover the descending mark $p\1_{[Z]}$ modulo $p^2$ exists by Theorem~\ref{thm:primary}, since $d_P(Z)=0$.

\section{Descending marks and joint recovery}\label{sec:global}

\begin{theorem}[Exact congruences for descent]\label{thm:desc}
Let $J$ be finite, $p$ prime and $a\ge1$. A function $z:\Cyc(J)\to\Z/p^a\Z$ is a descending mark on some finite cover if and only if
\begin{equation}\label{eq:desc}
        z([C])\equiv z([C_{p'}])\pmod{p^{\min(a,w_{J,p}(C))}}
                       \qquad(C\le J\text{ cyclic}).
\end{equation}
The cover may have $p$-group kernel. For $a=1$ one may use $J$ itself.
\end{theorem}
\begin{proof}
For necessity fix $C_p\ne1$ and choose a maximizing $u$ in~\eqref{eq:weight}. Put $V=\langle C,u\rangle=C_{p'}\langle u\rangle$. Its Sylow $p$-subgroup $\langle u\rangle$ is cyclic, and for $r\ne p$ its Sylow $r$-subgroups lie in $C_{p'}$. The group $V$ normalizes every $C_r$, since $u$ normalizes $C_{p'}$ and centralizes $C_p$. Thus in the full domain $\DD(J)$ we can take the identity coset in every summand $(C_r,V)$ for $r\mid |C|$. The resulting weight is $w_{J,p}(C)$. Proposition~\ref{prop:compare} and Lemma~\ref{lem:cycle} give~\eqref{eq:desc} since the mark descends.

For sufficiency, Lemma~\ref{lem:first} treats $a=1$. When $J$ is a $p$-group subtract the constant $z([1])$. Each remaining coefficient satisfies the divisibility required by Theorem~\ref{thm:primary}, or is zero modulo $p^a$. Add the realized terms and restore the constant.

\paragraph{Reduction to a normalizer.}
For general $J$, choose one representative $A$ per cyclic $p'$-class, including $1$. Write $N=N_J(A)$, choose $P\in\Syl_p(N)$, and put $H_A=AP$, $P^0=P\cap C_J(A)$. Define on cyclic subgroups of $P$
\[
 y([D])=
 \begin{cases}z([AD])&D\le P^0,\\ z([A])&D\not\le P^0.\end{cases}
\]
This is well defined since $P^0$ is normal in $P$. For $1\ne D\le P^0$, every root in $P$ used to compute $d_P(D)$ normalizes $A$, even when it does not centralize $A$. Therefore $w_{J,p}(AD)\ge1+d_P(D)$. Equation~\eqref{eq:desc} gives the required congruences for $y$ on $P$. Realize it there, pull it back along $H_A\to H_A/A\simeq P$ and induce to $J$. Denote the result by $f_A$ and put $m_A(C)=|(J/H_A)^C|$.

Both functions vanish unless $C_{p'}$ is conjugate into $A$. If $[C_{p'}]=[A]$, conjugate first to make $C_{p'}=A$ and then inside $N$ to make $C_p\le P^0$. Every representative $t$ of a fixed coset satisfies $t^{-1}At=A$ since $A$ contains all $p'$-elements of $H_A$. Moreover $t^{-1}C_pt$ lies in $C_{H_A}(A)=A\times P^0$, hence in $P^0$. Each summand in~\eqref{eq:ind} consequently has value $z([C])$. We have
\begin{equation}\label{eq:diag}
 f_A(C)=m_A(C)z([C]),\qquad
 m_A(C)\equiv m_A(A)=[N:H_A]\not\equiv0\pmod p ,
\end{equation}
where the equality of functions is modulo $p^a$. The congruence follows from Lemma~\ref{lem:cycle} or is immediate for $C=A$.

\paragraph{Isolating one class after deletion.}
Choose $b\ge a$ divisible by $\varphi(p^a)$. Raising a residue to $b$ gives one for a unit and zero for a nonunit. The realizable function
\[
                  f_A\,m_A^{b-1}\prod_{|B|<|A|}(1-m_B^b)
\]
uses the same list of cyclic $p'$-representatives in the product. It agrees with $z$ when $[C_{p'}]=[A]$ by~\eqref{eq:diag}. If $C_{p'}$ is conjugate into a proper subgroup of $A$, the factor indexed by its own representative kills the term. In all other cases $f_A$ vanishes. Sum over $A$.
\end{proof}

For any fixed modulus $M$, combine the prime-power realizations by fiber products and the Chinese remainder theorem. The kernel is nilpotent, being a direct product of $p$-groups. In fact the same cover works for every admissible function at that modulus, as there are only finitely many such functions.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Use the abelian-kernel cover $\pi:H\twoheadrightarrow G$ of Section~\ref{sec:relation}. Pull the vectors $z_d$ back along $\sigma$ of Proposition~\ref{prop:push}. Since $\sigma$ commutes with deletion and weakly increases weights, each coordinate satisfies~\eqref{eq:desc} on $H$ at every prime power dividing $M$. Realize all coordinates on a common cover $\rho:E\twoheadrightarrow H$ with nilpotent kernel. Equality of records forces equality of decoded values by~\eqref{eq:separate}. Assign these values to the used records and any value of the image of $f$ to unused records. Finally restrict all actions to a subgroup of $E$ minimal among those mapping onto $G$. As proved at the start of Proposition~\ref{prop:compare}, the resulting kernel is nilpotent and lies in the Frattini subgroup. Necessity was proved in Section~\ref{sec:comparison}. The two arguments apply with either choice of admissible subgroups.
\end{proof}

\subsection{When individual descent costs no channels}

\begin{corollary}[Two cases of individual descent]\label{cor:nil}
For any state $f$, requiring every channel to descend to $G$ leaves the minimum unchanged if either $M$ is a prime power or $G$ is nilpotent.
\end{corollary}
\begin{proof}
It suffices to choose a section of $c:\DD(G)\to\Cyc(G)$ in the full domain that commutes with deletion and preserves weights at every prime dividing $M$. Indeed, restrict a feasible assignment to the section. Theorem~\ref{thm:desc} then realizes all its coordinates by descending marks on a common cover, with separation inherited from~\eqref{eq:separate}.

\paragraph{One prime, arbitrary group.}
Let $M=p^a$. For each cyclic $p'$-class choose a representative $A$ and a Sylow $p$-subgroup $P$ of $N_G(A)$. Over $A$ take the identity cosets in the summands $(A_r,AP)$ for $r\mid|A|$. They are admissible since $P$ normalizes the characteristic subgroups of $A$ and the Sylow $r$-subgroups of $AP$ lie in $A$ for $r\ne p$.

For each class with $[C_{p'}]=[A]$ and $C_p\ne1$, conjugate so that $C_{p'}=A$. Choose a maximizing root $u$ for~\eqref{eq:weight} and conjugate $C,u$ together inside $N_G(A)$ to put $u$ in $P$. Then $C\le A\langle u\rangle\le AP$. Keep the points chosen over $A$ and take the identity coset of $(C_p,A\langle u\rangle)$ at $p$. This pair is admissible since $A$ centralizes $C_p$ and $\langle u\rangle$ is a cyclic Sylow $p$-subgroup of $A\langle u\rangle$. All chosen points are fixed by $u$. Thus the weight is preserved, and deletion gives precisely the chosen tuple over $A$ for every such class.

\paragraph{Nilpotent group, arbitrary modulus.}
Write $G=\prod_r G_r$ as a product of its Sylow subgroups. For each conjugacy class of nontrivial cyclic $A\le G_r$ fix a representative and a cyclic overgroup $L_A$ of largest order in $G_r$. For each cyclic class of $G$ take the product of the chosen representatives of its nontrivial parts. Attach to each such part $A$ the identity coset in the summand with
\[
                        V=L_A\times\prod_{s\ne r} G_s .
\]
These tuples form a section of $c$ commuting with deletions. A generator of $L_A$ at $r=p$ is unrestricted by all other stabilizers, giving $w_p(d)=w_{G,p}(C)$.
\end{proof}

\subsection{One cover for all optimal channel counts}

\begin{theorem}\label{thm:one}
For each finite $G$ there is a single finite cover with nilpotent kernel contained in the Frattini subgroup on which every recoverable state, at every modulus, is recoverable with its least possible number of channels. Put $n=|G|$ and $t=|\Cyc(G)|$. Whenever $M/\gcd(M,n)\ge t$, one channel on $G$ distinguishes all cyclic classes.
\end{theorem}
\begin{proof}
For each representative $C$, use the M\"obius function of its subgroup lattice to form the virtual $G$-set
\[
        [G:N_G(C)]\sum_{D\le C}|D|\mu(D,C)\,[G/D].
\]
This is $n$ times the classical rational idempotent~\cite{Gluck}. Its cyclic mark is $n\1_{[C]}$. Indeed, $|D|m_{G/D}(B)$ counts $g$ with $g^{-1}Bg\le D$. The inner sum counts precisely those giving equality with $C$, hence is either zero or $|N_G(C)|$. Taking linear combinations labels the $t$ classes by $0,n,\ldots,(t-1)n$. These residues are distinct under the stated condition. Reducing the orbit coefficients modulo $M$ gives an actual finite set.

It remains to treat only $2\le M\le n(t-1)$. At a given modulus, recoverability and the minimum depend only on the partition into fibers of $f$, since output labels may be renamed. There are only finitely many partitions of $\Cyc(G)$. For each recoverable one at each remaining modulus choose a cover attaining its minimum. Take their fiber product over $G$, using $G$ itself for an empty list. Its projections are surjective and all chosen actions pull back. Finally restrict to a subgroup minimal over $G$ as in Proposition~\ref{prop:compare}. All families still recover their states, and the kernel has the asserted properties.
\end{proof}

The actions and decoder in Theorem~\ref{thm:one} may depend on $f$ and $M$. Requiring one cover to realize every prescribed descending residue function at all precisions would fail already for $\F_p^2$ by Lemma~\ref{lem:line}.

\Needspace{15\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{2pt}

\end{document}